\documentclass[11pt,a4paper,twoside]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=152mm,top=30mm,bottom=29mm,hcentering,
            headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered,hypertexnames=false]{hyperref}
\hypersetup{allbordercolors={},
  pdftitle={Positive Density of Generalized Elite Primes of Every Even Period},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Prescribed periods and quadratic characters of generalized Fermat numbers},
  pdfkeywords={generalized elite primes, generalized Fermat numbers, Dirichlet density, cyclotomic fields}
}

\newtheorem{theorem}{Theorem}

\newtheorem*{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\sq}{^{\times 2}}
\newcommand{\logterm}{\log\frac{1}{s-1}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator*{\lcm}{lcm}

\makeatletter
\def\ps@paper{%
  \def\@evenhead{\small\thepage\hfil\textsc{Peiwei Wu and Qian Peng}\hfil\phantom{\thepage}}%
  \def\@oddhead{\small\phantom{\thepage}\hfil\textsc{Generalized elite primes of every even period}\hfil\thepage}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vskip 1.1em
    {\large\lineskip .5em\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vskip .75em
    {\normalsize\@date\par}
  \end{center}\vskip .6em}
\makeatother
\title{Positive Density of Generalized Elite Primes\\[.15em]of Every Even Period}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
Fix a positive integer \(h\) and put \(m=2^h+1\). We prove that for
a set of primes \(p\equiv1\pmod m\) of positive Dirichlet density,
every base \(b\) of order \(m\) modulo \(p\) gives a sequence
\(1+b^{2^n}\) of quadratic nonresidues of least period \(2h\).
This proves a conjecture of M\"uller and Reinhart and answers a
question of Li. In fact \(1+x\) is a nonsquare for every nonidentity
\(m\)-th root of unity modulo such a prime. For a finite set of
half-periods this stronger condition can hold simultaneously if and
only if the half-periods have the same parity. We express the density
in terms of cyclotomic square classes. Counting pairs of primes and
base residues, we also obtain the same logarithmic coefficient
\(2^{-h}\) for each word of \(h\) quadratic character signs.
\end{abstract}

\section{Prescribing the period}\label{sec:periods}

For an odd prime \(p\), write \(\chi_p\) for the quadratic character of
\(\F_p\), with \(\chi_p(0)=0\). Given an integer \(b>1\), put
\[
  F_{b,n}=1+b^{2^n}\quad(n\geq 0),\qquad r=v_2(p-1).
\]
Following M\"uller and Reinhart~\cite{MR}, we call \(p\) \emph{\(b\)-elite}
if \(\chi_p(F_{b,n})=-1\) for all sufficiently large \(n\). Its
\emph{period} is the least \(L>0\) for which
\(F_{b,r+L}\equiv F_{b,r}\pmod p\). Indeed, if \(p\nmid b\), then
\(b^{2^r}\) has odd order, and squaring permutes the subgroup it generates.
Thus every term on the cycle of an elite prime is a nonsquare. If
\(p\mid b\), all terms are \(1\) modulo \(p\).

M\"uller and Reinhart~\cite[Conjecture~4.2]{MR} conjectured that these
periods are unbounded as \(p\) and \(b\) vary. Li~\cite[Theorem~2]{Li}
realized every possible length through \(40\). Li then asked
\cite[\S4, p.~12]{Li} whether every even \(L\) occurs at a
prime \(p\) for which the largest prime factor \(q_L\) of \(2^{L/2}+1\)
divides \(p-1\).

\begin{corollary}[Prescribed periods]
For every \(L=2h>0\) there is a set of primes \(p\) of positive Dirichlet
density such that \(2^h+1\mid p-1\) and \(p\) is \(b\)-elite of exact
period \(L\) for every \(b\) of order \(2^h+1\) modulo \(p\).
The possible periods, with both \(p\) and \(b\) variable, are \(1\)
and all positive even integers.
\end{corollary}

The divisibility here includes every prime power in \(2^h+1\), so in
particular \(q_L\mid p-1\). For each such prime a base can be chosen
in \(2,\ldots,p-1\). The choice may depend on \(p\).

The congruence \(2^h\equiv-1\pmod{2^h+1}\) explains the choice of order.
After \(h\) squarings a base of this order becomes its inverse. The
difficulty is to make the sums of \(1\) and all the successive powers
nonsquares at the same prime. We first interpret the prescribed signs
as conditions on square classes in a cyclotomic field. We then count
reductions to prime fields by comparing the numbers of ring maps from
two orders, one quadratic over the other.

\newpage
\section{Prime densities and sign words}\label{sec:statements}

Write \(m_h=2^h+1\) for \(h\geq 1\), and let \(\mu_d(E)\) denote the
\(d\)-th roots of unity in a field \(E\). Call \(p\) \emph{suitable for \(h\)}
if
\begin{equation}\label{eq:subgroup}\tag{A1}
  m_h\mid p-1,\qquad
  \chi_p(1+x)=-1 \quad\text{for every }x\in\mu_{m_h}(\F_p)\setminus\{1\}.
\end{equation}
For a finite nonempty set \(S\) of positive integers put
\[
 M=\lcm_{h\in S}m_h,\quad \zeta_d=e^{2\pi i/d},\quad
 K=\Q(\zeta_M),\quad u(x)=x+x^{-1}.
\]
Let \(R\) be the dimension over \(\F_2\) of the span in \(K^\times/K\sq\)
of the classes of all \(u(x)\) with \(x\in\mu_{m_h}(\C)\setminus\{1\}\),
\(h\in S\). All these elements are nonzero since \(M\) is odd.

\begin{theorem}[Simultaneous nonresidues]\label{thm:A}
A prime suitable for every \(h\in S\) exists if and only if the members
of \(S\) have the same parity. In that case the set \(\mathcal P_S\)
of all such primes has Dirichlet density \(1/(\varphi(M)2^R)\) among
the rational primes. More precisely, for real \(s\downarrow1\),
\[
    \sum_{p\in\mathcal P_S}p^{-s}
        =\frac{1}{\varphi(M)2^R}\logterm+O_S(1).
\]
\end{theorem}

\begin{proof}[Proof of the corollary from Theorem~\ref{thm:A}]
Take \(S=\{h\}\). If \(p\in\mathcal P_S\), then \(\F_p^\times\)
contains elements of order \(m_h\) by cyclicity. To see cyclicity,
let \(e\) be the least common multiple of the element orders. For
each prime power exactly dividing \(e\), a suitable power of an
element attaining that part has precisely that prime-power order.
Multiplying these elements gives an element of order \(e\).
The root bound for \(X^e-1\) forces \(e=p-1\).

Choose a base \(b\) of order \(m_h\). Each \(b^{2^n}\) retains that order, so \eqref{eq:subgroup}
applies from \(n=0\). A return after \(j>0\) steps at any index \(n\)
is equivalent to \(m_h\mid 2^n(2^j-1)\), hence to \(2^j\equiv1\pmod{m_h}\).
Since \(2^h\equiv-1\pmod{m_h}\), the order of \(2\) divides \(2h\).
For every proper divisor \(j\) of \(2h\) we have \(j\leq h\), hence
\(0<2^j-1<m_h\). Thus the period is exactly \(2h\).

For the converse, let \(y=b^{2^r}\) on an elite cycle of length \(L\).
If \(y\ne1\), the classical parity argument~\cite[Theorem~2.7]{MR} gives
\[
 \prod_{j=0}^{L-1}(1+y^{2^j})=\frac{1-y^{2^L}}{1-y}=1
 \quad\text{in }\F_p .
\]
Taking characters gives \((-1)^L=1\). If \(y=1\), the period is \(1\),
as realized by \(p=3,\ b=2\).
\end{proof}

\begin{theorem}[Sign words]\label{thm:B}
Fix \(h\geq1\) and \(\eps=(\eps_0,\ldots,\eps_{h-1})\in\{\pm1\}^h\).
For an odd prime \(p\), let \(A_\eps(p)\) count the \(b\in\F_p^\times\)
of order \(m_h\) with \(\chi_p(1+b^{2^j})=\eps_j\) for \(0\leq j<h\).
Then as \(s\downarrow1\) through real values,
\begin{equation}\label{eq:words}\tag{A2}
   \sum_{p\ \mathrm{odd\ prime}} \frac{A_\eps(p)}{p^s}
         =2^{-h}\logterm+O_h(1).
\end{equation}
The next \(h\) signs repeat the first \(h\). Each word occurs at
infinitely many primes.
\end{theorem}

Theorem~\ref{thm:A} counts primes. Theorem~\ref{thm:B} counts pairs
\((p,b\bmod p)\), so several bases at the same prime may contribute.
At \(h=1\) both primitive cube roots give \(u(x)=-1\), so \(R=1\).
The conditions \(p\equiv1\pmod3\) and \(\chi_p(-1)=-1\) give precisely
\(p\equiv7\pmod{12}\). The prime density is \(1/4\) and the coefficient
for the negative word is \(1/2\) because both bases count.

\newpage
\section{Compatibility of the signs}\label{sec:compat}

We use two facts about \(K=\Q(\zeta_M)\) for odd \(M\).
The automorphisms of \(K\) are the substitutions
\(\sigma_a(\zeta_M)=\zeta_M^a\) with \(a\in(\Z/M\Z)^\times\), and
\(-1\) is a nonsquare in \(K\). Indeed, the cyclotomic polynomial
\(\Phi_d\) on the primitive \(d\)-th roots lies in \(\Z[X]\) by monic
division and induction in \(X^d-1=\prod_{e\mid d}\Phi_e(X)\). To
recall its irreducibility, let \(f\) be a monic irreducible factor over
\(\Q\) containing the root \(\xi\). All such factors are integral by
Gauss's lemma. If a different factor \(g\) contains \(\xi^\ell\) for a
prime \(\ell\nmid d\), then \(f(X)\mid g(X^\ell)\). Modulo \(\ell\),
the latter becomes \(\bar g(X)^\ell\), so \(\bar f\) and \(\bar g\)
have a common factor, contradicting separability of \(X^d-1\).
Iteration gives every primitive root in \(f\). This proves the
automorphism description and gives
\[
  [K(i):K]=[\Q(\zeta_{4M}):\Q(\zeta_M)]
           =\frac{\varphi(4M)}{\varphi(M)}=2.
\]

Suppose \(U\in K\) is real and nonzero, and \(U=z^2\) with \(z\in K\).
All conjugates of \(U\) have the same sign. In fact,
\(\bar z=z\) or \(\bar z=-z\), and complex conjugation commutes with
every \(\sigma_a\). Hence the images of \(z\) are either all real
or all purely imaginary. The same argument holds in any cyclotomic field.

\begin{lemma}[Product over a half-period]\label{lem:product}
Suppose \(x\ne1\) has order dividing \(2^h+1\) in \(\C^\times\)
or in \(\F_p^\times\) for \(p\) odd. Then
\begin{equation}\label{eq:product}\tag{B1}
  1+x^2=xu(x),\qquad
  \prod_{j=0}^{h-1} u(x^{2^j})=-1.
\end{equation}
\end{lemma}

\begin{proof}
The first identity follows from \(u(x)=x+x^{-1}\). We have
\(x^{2^h}=x^{-1}\) and \(x^2\ne1\), so
\[
 \prod_{j=0}^{h-1}u(x^{2^j})
   =x^{-(2^h-1)}\prod_{j=0}^{h-1}(1+x^{2^{j+1}})
   =x^{-(2^h-1)}\frac{1-x^{2^{h+1}}}{1-x^2}
   =x^2\frac{1-x^{-2}}{1-x^2}=-1. \qedhere
\]
\end{proof}

Every element of odd order is a square in its own cyclic group.
Thus \(u(x)\) represents the square class of \(1+x^2\), one step
farther along the orbit. Since squaring permutes the nonidentity
\(m_h\)-th roots, \eqref{eq:subgroup} asks for \(\chi_p(u(x))=-1\)
on this entire set once \(m_h\mid p-1\). Taking characters in
\eqref{eq:product} now forces
\[
  \chi_p(-1)=(-1)^h .
\]
This excludes every prime when \(S\) contains members of opposite
parity. To prove sufficiency we must decide when assigning the sign
\(-1\) to each of the generators in Theorem~\ref{thm:A} respects all
relations among their square classes.

\begin{proposition}\label{prop:relations}
Suppose that the members of \(S\) have the same parity. If a product
of the \(u(x)\) in Theorem~\ref{thm:A} is a square in \(K\), then
the number of its factors is even.
\end{proposition}

\begin{proof}
First take \(S=\{h\}\) and suppose \(U\) is a square with \(k\) factors.
Multiply its images under the \(h\) automorphisms \(\sigma_{2^j}\)
for \(0\leq j<h\). Interchanging the products and applying
\eqref{eq:product} to each factor gives
\[
  \prod_{j=0}^{h-1}\sigma_{2^j}(U)=(-1)^k .
\]
The left side is a square in \(K\), so \(k\) is even.

For general \(S\), group its members by the value \(t=v_2(h)\).
For each nonempty group \(S_t\) write
\[
   H_t=\lcm_{h\in S_t}h,\qquad M_t=\lcm_{h\in S_t}m_h .
\]
Every quotient \(H_t/h\) in the group is odd. Thus each \(m_h\) in
this group divides \(2^{H_t}+1\), and so does \(M_t\). If all the
\(h\) are odd, there is only one group. The preceding product argument
applies with \(H_0\) in place of \(h\), since \eqref{eq:product} holds
also for roots of proper divisor orders.

Suppose now that all the \(h\) are even. The \(M_t\) are pairwise
coprime. Indeed, a prime \(\ell\mid m_h\) is odd and
\(\ord_\ell(2)\) divides \(2h\) but does not divide \(h\).
Consequently \(v_2(\ord_\ell(2))=v_2(h)+1\), which determines \(t\).

Write the proposed square as \(U=\prod_t U_t\), where \(U_t\) consists
of \(k_t\) factors from \(S_t\). Each \(U_t\) is a nonzero real element
of \(\Q(\zeta_{M_t})\). By the Chinese remainder theorem we can choose
any invertible exponent modulo \(M_t\) and simultaneously choose
exponent \(1\) modulo all other \(M_{t'}\). All images of \(U\) have
the same sign. Holding the other factors fixed therefore shows that
the conjugates of \(U_t\) have constant sign. As \(H_t\) is even,
\[
    0<\prod_{j=0}^{H_t-1}\sigma_{2^j}(U_t)=(-1)^{k_t}
\]
by \eqref{eq:product}. Hence each \(k_t\) is even.
\end{proof}

\section{The rank of a single orbit}\label{sec:rank}

We now restrict attention to the first half of one squaring orbit.
The following computation gives the exponent in Theorem~\ref{thm:B}.

\begin{proposition}\label{prop:rank}
Let \(m=2^h+1\), \(\zeta=\zeta_m\) and \(K=\Q(\zeta)\). The \(h\)
classes of \(1+\zeta^{2^j}\), \(0\leq j<h\), are linearly independent
in \(K^\times/K\sq\).
\end{proposition}

\begin{proof}
Write \(a_j=1+\zeta^{2^j}\) and \(u_j=u(\zeta^{2^j})\).
For \(1\leq j<h\) we have \(a_j=\zeta^{2^{j-1}}u_{j-1}\).
At the first index the identity is
\(a_0=\zeta^{-2^{h-1}}u_{h-1}\), since \(\zeta^{-2^h}=\zeta\).
These powers of \(\zeta\) are squares. It suffices to prove
independence of the \(u_j\).

Under the automorphism \(\sigma_{2^k}\) with \(0\leq k<h\),
inversion invariance of \(u\) gives
\begin{equation}\label{eq:signmatrix}\tag{B2}
  \sigma_{2^k}(u_j)=2\cos\!\left(\frac{2\pi\,2^a}{m}\right),
   \qquad 0\leq a<h,\quad a\equiv j+k\pmod h .
\end{equation}
For \(a<h-1\) we have \(2^a\leq2^{h-2}<m/4\), whereas
\(m/4<2^{h-1}<3m/4\). Hence row \(k\) has just one negative entry,
in column \(h-1-k\). A nonempty proper subproduct is negative in
a row whose negative column was chosen and positive in a row whose
negative column was omitted. Such a product cannot be a square by
the constant-sign observation in Section~\ref{sec:compat}. The full
product is \(-1\) by \eqref{eq:product}, also a nonsquare in \(K\).
For \(h=1\) this is the only nonempty product to consider.
\end{proof}

The full product explains the role of the odd conductor. Indeed,
\[
  \prod_{j=0}^{h-1}a_j=\frac{1-\zeta^{2^h}}{1-\zeta}
    =-\zeta^{-1}.
\]
In \(K(i)\) this is \((i\zeta^{(m-1)/2})^2\), so the rank drops.

There are no further relations even over \(K(i,\sqrt2)=\Q(\zeta_{8m})\).
In fact, every automorphism in \eqref{eq:signmatrix} extends to this
field by choosing its exponent to be \(1\bmod8\) and \(2^k\bmod m\).
The real representatives of nonempty proper subproducts still take
both signs. Thus the rank over either enlarged field is \(h-1\).

For \(b\) of order \(m\) in \(\F_p^\times\), the same telescoping
identity gives
\[
   \prod_{j=0}^{h-1}\chi_p(1+b^{2^j})
      =\chi_p(-b^{-1})=\chi_p(-1).
\]
A word therefore determines \(p\bmod4\). The sum in \eqref{eq:words}
runs over both classes.

\section{Counting maps to prime fields}\label{sec:maps}

The estimate we need is the degree-one part of the logarithm of an
ideal zeta function. Our proof for orders uses only real \(s>1\) and
applies whether or not the number field is Galois over \(\Q\).

\begin{lemma}\label{lem:maps}
Let \(A\) be a subring containing \(1\) in a number field, free of
rank \(d\) over \(\Z\) and spanning the field over \(\Q\). Let \(B\)
be a finite set of primes such that \(A/pA\) is a product of finite
fields for every \(p\notin B\). Write \(\rho_A(p)\) for the number of
unital ring maps \(A\to\F_p\). Then
\begin{equation}\label{eq:maps}\tag{C1}
   \sum_{p\notin B}\rho_A(p)p^{-s}
       =\logterm+O_{A,B}(1) \qquad (s\downarrow1).
\end{equation}
\end{lemma}

\begin{proof}
For a finite-index ideal \(I\) write \(N(I)=[A:I]\), and put
\(D=\prod_{p\in B}p\). We first count ideals with index prime to \(D\).
We claim that
\[
   C(X)=\#\{I\text{ ideal of } A:N(I)\leq X,\ \gcd(N(I),D)=1\}
                 \asymp_{A,B} X \qquad (X\to\infty).
\]
Fix a \(\Z\)-basis of \(A\) and use the maximum norm in these coordinates.
The matrix \(T_\alpha\) of multiplication by \(\alpha\) depends linearly
on its coordinates and has integer entries for \(\alpha\in A\). For
\(0\ne\alpha\in A\) the matrix is invertible over \(\Q\), and the
integer lattice index formula gives
\[
   N(\alpha A)=|\det T_\alpha|\leq c_1\|\alpha\|^d .
\]

For the upper bound, suppose \(N(I)=n\). The box
\(\{0,\ldots,\lfloor n^{1/d}\rfloor\}^d\) contains more than \(n\)
vectors. Two in the same class modulo \(I\) give a nonzero difference
\(\alpha\in I\) of norm at most \(n^{1/d}\). Hence
\([I:\alpha A]\leq c_1\). With \(k=\lceil c_1\rceil!\), the group
\(I/\alpha A\) is killed by \(k\), so
\[
  \alpha A\subseteq I\subseteq k^{-1}\alpha A .
\]
The quotient of the outer lattices has \(k^d\) elements. Thus each
\(\alpha\) accounts for boundedly many ideals, and there are \(O_A(X)\)
possible vectors \(\alpha\) for \(n\leq X\).

For the lower bound, extend \(T_v\) by linearity to real vectors \(v\).
By continuity at \(1\), the inverses \(T_v^{-1}\) exist and are
uniformly bounded on a small closed box \(V\) of positive volume
about \(1\). Counting by coordinates gives \(\gg_{A,B} T^d\) lattice
points \(\alpha\equiv1\pmod{DA}\) in \(TV\) for large \(T\). Each
generates an ideal of index \(O_A(T^d)\) prime to \(D\), since
\(T_\alpha\) is the identity modulo \(D\).
If \(\alpha A=\beta A\) for two such points, then \(\beta=\alpha w\)
with \(w\in A\). The coordinate vector \(w=T_{\alpha/T}^{-1}(\beta/T)\)
is bounded independently of \(T\), so only boundedly many points
generate the same ideal. Taking \(T=cX^{1/d}\) for small \(c>0\)
gives the lower bound.

Integrating each nonnegative summand now gives
\[
 Z(s)=\sum_{\gcd(N(I),D)=1}N(I)^{-s}
     =s\int_1^\infty C(X)X^{-s-1}\,dX
     \asymp_{A,B}\frac{1}{s-1}
     \qquad(s\downarrow1).
\]
To compute the Euler factors, note that \(nA\subseteq I\) when
\(N(I)=n\). The Chinese remainder decomposition of \(A/nA\) expresses
\(I\) uniquely as an intersection of ideals of prime-power index, one
for each prime dividing \(n\). Conversely ideals of coprime indices
are comaximal since they contain the corresponding integer multiples
of \(A\). Their intersection has index the product of the indices.
This gives an Euler product for \(Z(s)\).

Fix \(p\notin B\) and write
\[
    A/pA=\prod_{j=1}^{\ell}k_j,\qquad
    |k_j|=p^{f_j},\qquad \sum_{j=1}^{\ell} f_j=d .
\]
We count ideals of index \(p^a\) in the quotient \(A/p^a A\) for
\(a\geq1\). The coordinate idempotents lift uniquely to this ring.
Indeed, when lifting from \(p^b\) to \(p^{b+1}\), replacing any
lift \(e\) by \(e+p^bz\) changes \(e^2-e\) modulo \(p^{b+1}\) by
\(p^b(2e-1)z\). Freeness over \(\Z\) allows division of the error
by \(p^b\) modulo \(p\), and \((2e-1)^2\equiv1\pmod{pA}\). Thus
exactly one \(z\bmod pA\) corrects the error. Products of distinct
lifted idempotents lift \(0\) and hence vanish. Their sum is
idempotent and lifts \(1\), so equals \(1\).

Let \(C_j\) be the resulting component of \(A/p^a A\) with residue
field \(k_j\). Every element nonzero modulo \(pC_j\) is a unit, since
one can lift an inverse and correct the nilpotent error by a finite
geometric series. Hence every nonzero element is \(p^b\) times a unit
for the largest \(b<a\) such that it belongs to \(p^bC_j\). Taking
the least such \(b\) among the nonzero elements of an ideal shows that
the ideals are exactly \(p^bC_j\), \(0\leq b\leq a\), including zero.
Multiplication by \(p^b\) identifies \(A/pA\) with
\(p^b A/p^{b+1}A\) by freeness. Projecting to the \(j\)-th component
shows that each successive layer there has size \(p^{f_j}\).
In particular \([C_j:p^bC_j]=p^{bf_j}\).

The ideals of index \(p^a\) therefore correspond to the tuples of
nonnegative integers with \(\sum_j b_jf_j=a\). Summing over \(a\)
gives the local factor \(\prod_j(1-p^{-sf_j})^{-1}\).
A unital map to \(\F_p\) selects exactly one component of \(A/pA\),
and a field \(k_j\) admits such a map precisely when \(f_j=1\), in
which case it is unique. Consequently
\[
  \log Z(s)=\sum_{p\notin B}\rho_A(p)p^{-s}+O_d(1).
\]
Terms with \(f_j\geq2\) and higher powers in the logarithm contribute
\(O_d(p^{-2})\) at each prime, uniformly for \(s>1\). Comparing this
formula with the logarithm of the two-sided estimate for \(Z(s)\)
proves \eqref{eq:maps}.
\end{proof}

\section{From square classes to primes}\label{sec:count}

For odd \(M>1\) put \(A=\Z[\zeta_M]\) and \(K=\Q(\zeta_M)\).
The cyclotomic argument in Section~\ref{sec:compat} identifies \(A\)
with \(\Z[X]/(\Phi_M)\), free of rank \(\varphi(M)\).
For \(p\nmid 2M\), the polynomial \(X^M-1\) is separable modulo \(p\).
Its cyclotomic factors for proper divisors of \(M\) account for every
root of smaller order. Thus the roots of \(\Phi_M\bmod p\) have exact
order \(M\), and \(A/pA\) is a product of finite fields. The set \(T_p\)
of unital maps \(A\to\F_p\) consists of evaluations at the elements of
order \(M\). Thus \(|T_p|=\varphi(M)\) if \(M\mid p-1\), and \(T_p\) is
empty otherwise.

\begin{lemma}\label{lem:average}
For \(0\ne v\in A\) and real \(s\downarrow1\),
\begin{equation}\label{eq:average}\tag{D1}
  \sum_{p\nmid 2M}p^{-s}\sum_{\tau\in T_p}\chi_p(\tau(v))
  =\begin{cases}
    \displaystyle\logterm+O_{M,v}(1),&v\in K\sq,\\[4pt]
    O_{M,v}(1),&v\notin K\sq.
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Omit the primes dividing the nonzero determinant of multiplication
by \(v\) on \(A\). This makes \(v\) a unit in every component of
\(A/pA\). Any finite set of primes contributes only a bounded term.
If \(v=w^2\) in \(K\), choose a positive integer \(n\) with \(nw\in A\).
Away from primes dividing \(n\), applying \(\tau\) to
\((nw)^2=n^2v\) gives \(\chi_p(\tau(v))=1\). The first line follows
from Lemma~\ref{lem:maps} for \(A\).

Otherwise \(A'=A[\sqrt v]\) is an order in \(K(\sqrt v)\), free over
\(A\) with basis \(1,\sqrt v\) since \(Y^2-v\) is irreducible over
\(K\). On each component field of \(A/pA\), its reduction amounts to
adjoining a root of \(Y^2-\bar v\). This polynomial is separable,
so the quotient is a field or a product of two fields. A map
\(\tau\in T_p\) has exactly \(1+\chi_p(\tau(v))\) extensions to
\(A'\to\F_p\), one per square root of \(\tau(v)\). It follows that
\[
  \rho_{A'}(p)-\rho_A(p)=\sum_{\tau\in T_p}\chi_p(\tau(v)).
\]
Apply \eqref{eq:maps} to both orders with the same exceptional set.
The two logarithms cancel, proving the second line.
\end{proof}

\subsection*{Simultaneous sign conditions}

Let \(v_1,\ldots,v_d\in A\setminus\{0\}\) and fix signs
\(\eps_j\in\{\pm1\}\). Let \(N_\eps(p)\) count the maps \(\tau\in T_p\)
with \(\chi_p(\tau(v_j))=\eps_j\) for all \(j\). Outside a finite set of primes,
all \(\tau(v_j)\) are nonzero, so
\[
  N_\eps(p)=2^{-d}\sum_{\tau\in T_p}
          \prod_{j=1}^{d}\bigl(1+\eps_j\chi_p(\tau(v_j))\bigr).
\]
Sending the \(j\)-th basis vector of \(\F_2^d\) to the class of \(v_j\)
defines a linear map to \(K^\times/K\sq\). Let \(R\) be its rank.
Its kernel \(\mathcal D\) consists of the \(2^{d-R}\) subsets \(J\)
for which \(\prod_{j\in J}v_j\) is a square in \(K\), identifying each
subset with its indicator vector. Expanding and applying \eqref{eq:average}
to all products, including the empty one, gives
\begin{equation}\label{eq:coefficient}\tag{D2}
 \sum_{p\nmid 2M}N_\eps(p)p^{-s}
  =\left(2^{-d}\sum_{J\in\mathcal D}\prod_{j\in J}\eps_j\right)
       \logterm+O(1).
\end{equation}
The coefficient is \(2^{-R}\) if every relation has sign \(+1\).
If some relation has sign \(-1\), translating by it pairs terms
of opposite signs in the sum over \(\mathcal D\).

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By \eqref{eq:product}, \(\chi_p(-1)=(-1)^h\) must hold for every
\(h\in S\) at a common suitable prime. Conversely, suppose the
half-periods have the same parity. Take the \(u(x)\) of the theorem
and prescribe only negative signs. Proposition~\ref{prop:relations}
ensures that every relation has sign \(+1\).

Each \(\tau\in T_p\) sends \(\zeta_M\) to an element of order \(M\),
hence identifies each group of \(m_h\)-th roots with the full subgroup
of order \(m_h\) in \(\F_p^\times\), independently of the map.
By \eqref{eq:product}, all \(\varphi(M)\) maps succeed at a prime in
\(\mathcal P_S\) and none succeed elsewhere. Dividing
\eqref{eq:coefficient} by \(\varphi(M)\) proves the asymptotic.
After division by \(\log(1/(s-1))\) the limit is the asserted
positive Dirichlet density.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take \(M=m_h\) and \(v_{j+1}=1+\zeta_M^{2^j}\) for \(0\leq j<h\)
with the corresponding signs of the word. By Proposition~\ref{prop:rank}
the rank is \(h\), so only the empty relation contributes. Each
successful evaluation gives one base \(b=\tau(\zeta_M)\), and each
counted base gives one evaluation. Thus \(N_\eps(p)=A_\eps(p)\)
and the coefficient in \eqref{eq:coefficient} is \(2^{-h}\).
The error is \(O_h(1)\) since the list of products is fixed by \(h\).
No prime dividing \(M\) can admit an element of order \(M\).
This proves \eqref{eq:words}. Since \(A_\eps(p)\leq\varphi(M)\),
divergence gives infinitely many primes.

Finally \(b^{2^{j+h}}=b^{-2^j}\). For \(x=b^{2^j}\) the identity
\(1+x^{-1}=(1+x)/x\) gives the same character on the two halves,
since \(x\) has odd order. The residue period is \(2h\) even if the
signs have shorter period.
\end{proof}

\section{Examples}\label{sec:examples}

\subsection*{A subgroup and a single orbit}

For \(h=4\) the base \(36\bmod409\) has order \(17\) and gives
eight nonsquares on its cycle. Yet \(36^{11}\equiv5\pmod{409}\) and
\(1+5\equiv64^2\pmod{409}\). Thus a single elite orbit can occur
without \eqref{eq:subgroup}. At \(p=7753\), the powers of \(1701\)
give all \(17\) roots and every nonidentity root passes the test.

We compute the density in this example. Up to inversion the
nontrivial roots are \(\zeta_{17}^k\) for \(1\leq k\leq8\).
Squaring gives two orbits on the pairs, with indices
\((1,2,4,8)\) and \((3,6,5,7)\). By \eqref{eq:product} each orbit
contributes a product \(-1\) of the corresponding \(u\)'s. To check
for further relations put
\[
   s_{ak}=\begin{cases}
       1,&17<4(ak\bmod17)<51,\\
       0,&\text{otherwise},
   \end{cases}
   \qquad 1\leq a,k\leq8 .
\]
These are the indicators of the negative conjugates. The leading
\(7\times7\) minor has determinant \(3\), and the all-ones vector
belongs to the kernel over \(\F_2\). Thus only the empty and full
products have all signs positive. The two orbit products exhaust the
all-negative possibilities, since the solutions form a coset of this
kernel. Both equal \(-1\), a nonsquare. The only nonempty square
relation is therefore the full product, giving \(R=7\). The prime
density is \(1/(16\cdot 2^7)=1/2048\), whereas each word of length
four has coefficient \(1/16\).

\subsection*{Two half-periods at one prime}

For \(S=\{1,3\}\) the group of cube roots lies in the group of ninth
roots. The primitive ninth roots give three inverse pairs, of rank
\(3\) by Proposition~\ref{prop:rank}. Their three \(u\)'s multiply to
\(-1\), which already accounts for the nonidentity cube roots. Thus \(R=3\)
and the density is \(1/48\). The prime \(199\) works for both groups,
with generators \(106\) and \(162\), respectively.

For \(S=\{2,4\}\) the conductors \(5\) and \(17\) are coprime.
A square relation must have constant sign separately on each group
by the argument of Proposition~\ref{prop:relations}. For the two
inverse pairs at conductor \(5\), only the empty product and the
full product have constant sign, with values \(1\) and \(-1\).
At conductor \(17\) there are two products of each sign, as above.
The two selected values multiply to a square exactly when they agree,
since \(-1\) is a nonsquare in \(\Q(\zeta_{85})\).
The four resulting relations, including the empty one, form a kernel
of dimension \(2\) on the ten inverse pairs. Thus \(R=10-2=8\) and
the density is \(1/(64\cdot 2^8)=1/16384\). The prime \(14281\) works with generators
\(132\) and \(2369\), respectively.

\newpage
\subsection*{An elite cycle of length \(42\)}

For an example beyond the range of Li's Theorem~2, take
\[
 p=2{,}965{,}374{,}343,\qquad b=76{,}976{,}132,\qquad m=2^{21}+1 .
\]
Trial division through \(\lfloor\sqrt p\rfloor=54{,}455\) proves that
\(p\) is prime. We have
\[
    p-1=1414m,\qquad m=2{,}097{,}153=3^2\cdot43\cdot5419 .
\]
Modular exponentiation gives \(b^m\equiv1\pmod p\) and the following
residues for the three prime divisors \(q\) of \(m\).
\[
 \renewcommand{\arraystretch}{1.3}
 \begin{array}{c|rrr}
 q&3&43&5419\\ \hline
 b^{m/q}\bmod p&1{,}808{,}633{,}601&803{,}614{,}999&1{,}076{,}101{,}628
 \end{array}
\]
None is \(1\), so \(\ord_p(b)=m\), including the full power of \(3\).

Starting with \(x_0=b\), set \(x_{j+1}=x_j^2\bmod p\). The first
\(42\) residues are distinct, \(x_{42}=x_0\), and \(x_{43}=x_1\).
Euler's criterion gives
\[
   (1+x_j)^{1{,}482{,}687{,}171}\equiv -1\pmod p
       \qquad(0\leq j<42).
\]
Thus \(p\) is \(b\)-elite of exact period \(42\), both from index zero
and from the defining index \(r=v_2(p-1)=1\).

The same prime fails the full subgroup condition \eqref{eq:subgroup}
for \(h=21\). Indeed, \(b^3\ne1\) is an \(m\)-th root of unity and
\[
   1+b^3\equiv1{,}019{,}501{,}806\equiv(1{,}149{,}644{,}226)^2\pmod p.
\]
The accompanying program \texttt{verify.py} reproduces these calculations.

\pdfbookmark[1]{Formalization}{formalization}
\section*{Formalization}
The archive \texttt{ElitePrimes-lean4.tar.xz} contains Lean~4 proofs of
Theorems~\ref{thm:A} and~\ref{thm:B}, the prescribed-period corollary,
Lemmas~1, 4 and~5, and Propositions~2 and~3. Its \texttt{README.md}
lists the corresponding declarations and explains how to replay the proofs.

\pdfbookmark[1]{Author contributions and AI disclosure}{disclosure}
\section*{Author contributions and AI disclosure}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\pdfbookmark[1]{References}{references}

\end{document}